\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The first player's score in scoring Maker-Maker games}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{question}[theorem]{Question}

\newcommand{\Ls}{\mathrm{Ls}}
\newcommand{\file}[1]{\texttt{#1}}

\title{The first player's score in scoring Maker-Maker games}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Two players take turns claiming the vertices of a hypergraph until none is left. The score is the number of edges that
belong completely to the first player minus the number of edges that belong completely to the second. Bagan, Deschamps,
Duch\^ene, Durain, Effantin, Gledel, Oijid, and Parreau conjectured that with best play the score is at most
$(\Delta+1)/2$ if no edge is repeated, where $\Delta$ is the maximum degree. We prove this by a small change in their own
argument for the weaker bound $\Delta$. The proof shows more: if no edge is repeated, the score is at most the largest of the
numbers $(\deg(x)+\varepsilon(x))/2$, where $x$ runs through the vertices and $\varepsilon(x)$ is $1$ if $\{x\}$ is an edge and
$0$ otherwise. There is also a version for edges with nonnegative weights. In particular, the score is at most $\Delta/2$ if
every edge has at least two vertices. This cannot be improved, however large the edges are: for every $k\ge2$ and every
large $d$ there is a hypergraph without repeated edges that has maximum degree $d$ and score $\lfloor d/2\rfloor$ and
in which all edges have $k$ vertices.
\end{abstract}

\maketitle

\section{Introduction}

Let $H=(V,E)$ be a finite hypergraph with at least one vertex, whose edges are nonempty sets of vertices. An edge may be
repeated, and then it is counted as often as it occurs. (An empty edge would count for both players and change nothing, so we
leave it out.) Two players, Left and Right, take turns, and Left begins. A move claims one vertex that is still free, and the
game ends when no vertex is free. Let $L$ and $R$ be the sets of vertices that Left and Right have then. The \emph{score} is the number of edges contained in $L$ minus the number of
edges contained in $R$. Left wants it to be large, and Right wants it to be small. The score that results when both play best
is denoted by $\Ls(H)$. This is the scoring positional game in the Maker-Maker convention, which was introduced by Bagan,
Deschamps, Duch\^ene, Durain, Effantin, Gledel, Oijid, and Parreau \cite{BDDDEGOP}. The degree $\deg(x)$ of a vertex $x$ is
the number of edges that contain $x$, and $\Delta(H)$ is the largest degree.

In \cite[Lemma 7]{BDDDEGOP} it is proved that $0\le\Ls(H)\le\Delta(H)$. The upper bound is attained when all edges are copies
of the same edge $\{x\}$. Without repeated edges, the best example that the authors know is a star: the edge $\{x\}$ and
$\Delta-1$ edges $\{x,y\}$ with different vertices $y$. Its score is $\lfloor(\Delta+1)/2\rfloor$. They conjecture that no
hypergraph without repeated edges (a \emph{simple} hypergraph, in their words) with the same $\Delta$ has a larger score.

\begin{conjecture}[Bagan et al.\ {\cite[Conjecture 8]{BDDDEGOP}}]\label{conj}
If no edge of $H$ is repeated, then $\Ls(H)\le(\Delta(H)+1)/2$.
\end{conjecture}

If all edges have two vertices, that is, for graphs, they give an exact formula for the score \cite[Theorem 11]{BDDDEGOP},
which implies $\Ls(H)\le\Delta(H)/2$ \cite[Corollary 13]{BDDDEGOP}. The conjecture is repeated in the thesis of Oijid
\cite[Conjecture 6.10]{Oijid}. We know of no earlier proof.

We prove a sharper statement, and we prove it for edges with weights. Suppose that no edge is repeated and that every edge $e$
has a weight $w(e)\ge0$. The score is now the total weight of the edges contained in $L$ minus the total weight of the edges
contained in $R$, and $\Ls(H,w)$ is the score when both play best. For a vertex $x$ let
\begin{equation}\label{eq:c}
c(x)=w(\{x\})+\frac12\sum_{e\ni x,\ e\ne\{x\}}w(e),
\end{equation}
where $w(\{x\})=0$ if $\{x\}$ is not an edge. So every edge that contains $x$ counts one half of its weight, except for the
edge $\{x\}$, which counts its full weight.

\begin{theorem}\label{thm:bound}
If Left begins with the vertex $x$, then Right can keep the score at most $c(x)$. Hence $\Ls(H,w)\le\max_{x\in V}c(x)$.
\end{theorem}

If all weights are $1$, then $c(x)=(\deg(x)+1)/2$ if $\{x\}$ is an edge, and $c(x)=\deg(x)/2$ if it is not. An edge that is repeated
$r$ times can be replaced by one edge of weight $r$. So the theorem has the following consequence.

\begin{corollary}\label{cor:conj}
Conjecture~\ref{conj} is true. If every edge of $H$ has at least two vertices, then even $\Ls(H)\le\Delta(H)/2$, and this holds
with repeated edges as well.
\end{corollary}

The proof refines the authors' own proof of $\Ls(H)\le\Delta(H)$. There Left begins with $x$, and Right deletes $x$ and all
edges that contain $x$, each of which can bring Left at most $1$, and plays well on the rest. In our proof Right deletes
only $x$ from these edges and counts each of them with half its weight from then on. This is a small step, and the idea of
removing the first move is that of \cite{BDDDEGOP}. Galliot, Oijid, and S\'enizergues bound the score of another game in the
same way \cite[Lemma 5]{GOS}.

A bound by one half of the effect of a single move was proved before for another scoring game. Bensmail and Mc Inerney
\cite[Theorem 2.2]{BM} let two players color the edges of a graph in turn, and a player captures a vertex if more than half
of its edges have the color of this player. They show that the first player captures at most $2$ vertices more than the
second. In their proof the second player follows a strategy of the first player, as if the first move had not been made.
Cambie and Provoost \cite[Proposition 1]{CP} note that the argument applies to two more games. It also gives a second proof
of Theorem~\ref{thm:bound}, because the score changes by at most $2c(x)$ when $x$ passes from Right to Left.

In Section~\ref{sec:equality} we ask when the bound is attained. If no edge has more than two vertices, there is a simple answer
(Proposition~\ref{prop:small}). For large edges one might expect a smaller bound. If all edges have $k$ vertices and
$\Delta\le k/2$, the score is in fact $0$ (Section~\ref{sec:question}). But for every $k\ge2$ and every large $\Delta$ the score
$\lfloor\Delta/2\rfloor$ is attained by a hypergraph without repeated edges in which all edges have $k$ vertices
(Theorem~\ref{thm:uniform}).

\section{Proof of the bound}

We need the fact that it is no disadvantage to begin.

\begin{lemma}[Bagan et al.]\label{lem:first}
We have $\Ls(H,w)\ge0$. If Right begins instead of Left, he can keep the score at most $0$.
\end{lemma}

\begin{proof}
Without weights this is a part of \cite[Lemma 7]{BDDDEGOP}, and the argument is the usual strategy stealing. The rules treat
both players alike, so the two statements say the same. Suppose that they are false for some $(H,w)$. The game is finite, so
the second player has a strategy that always ends with a score in his favor. Then the first player can use it too. She claims any vertex $v$.
From then on she imagines that $v$ is still free and that she is the second player, and she follows the strategy. When it tells her
to claim $v$, she claims any other free vertex, and this vertex takes the role of $v$. At the end only $v$ is free in the
imagined game. Whoever gets it there, in reality it is hers. So she has all vertices that the strategy
gives her, and perhaps $v$ in addition. Since no weight is negative, an additional vertex never harms its owner. So the first
player always ends with a score in her favor, although the second player follows his strategy. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bound}]
Let Left begin with $x$, and let $V'=V\setminus\{x\}$. Let $H'$ be the hypergraph on $V'$ with the edges $e\setminus\{x\}$ for
all $e\in E$ other than $\{x\}$. The weight of $e\setminus\{x\}$ is $w(e)$ if $x\notin e$, and $w(e)/2$ if $x\in e$. (If the same
set arises twice, the weights are added.) Right now plays as the first player on $H'$, and by Lemma~\ref{lem:first} he can reach a
score $\sigma'\le0$ there. (If $V'$ is empty, the game is over and $\sigma'=0$.) We compare $\sigma'$ with the score $\sigma$ on $H$.
Let $S=L\setminus\{x\}$ at the end of the game, so that $V'$ is the disjoint union of $S$ and $R$.

An edge $e$ with $x\notin e$ contributes the same to $\sigma$ and to $\sigma'$. Let $x\in e\ne\{x\}$. Then $e$ is not contained in $R$.
If $e\setminus\{x\}\subseteq S$, then $e$ contributes $w(e)$ to $\sigma$ and $w(e)/2$ to $\sigma'$. If
$e\setminus\{x\}\subseteq R$, it contributes $0$ to $\sigma$ and $-w(e)/2$ to $\sigma'$. If $e\setminus\{x\}$ contains vertices of both
players, it contributes nothing to $\sigma$ and $\sigma'$, and we say that $e$ is \emph{split}. Finally, the edge $\{x\}$ contributes
$w(\{x\})$ to $\sigma$. Together with \eqref{eq:c} this gives
\begin{equation}\label{eq:identity}
\sigma=c(x)+\sigma'-\frac12\sum_{e\text{ split}}w(e),
\end{equation}
and therefore $\sigma\le c(x)$.
\end{proof}

The proof uses only two properties of the score: it changes its sign when the players exchange their sets, and an additional
vertex never harms its owner. So it gives a little more. Let $f$ be any real function on the subsets of $V$ with
$f(V\setminus S)=-f(S)$ for all $S$ and $f(S)\le f(T)$ for $S\subseteq T$, and let $f(L)$ be the score. If Left begins with $x$, then
Right can keep the score at most half of the maximum of $f(S\cup\{x\})-f(S)$ over all $S\subseteq V\setminus\{x\}$. To see this, let
$S=L\setminus\{x\}$ and $\sigma'=(f(S\cup\{x\})+f(S))/2$. As a function of $S$, the number $\sigma'$ has the same two properties on
$V\setminus\{x\}$. Right begins there, so he can keep it at most $0$, as in Lemma~\ref{lem:first}. The score is
$f(S\cup\{x\})=\sigma'+(f(S\cup\{x\})-f(S))/2$.

This more general statement is not a new principle. The game of Bensmail and Mc Inerney is a special case: $V$ is the set of
edges of a graph, and $f(L)$ is the number of vertices that Left captures minus the number that Right captures. When one edge
passes from Right to Left, this changes by at most $4$, because the edge has two ends. So the bound is $2$, as in
\cite[Theorem 2.2]{BM}.

\section{When the bound is attained}\label{sec:equality}

\subsection{Edges with at most two vertices}

In this case no edge is ever split, and the score can be computed easily. For graphs without weights the next statement is
\cite[Theorem 11]{BDDDEGOP}, with the same proof, and the case of equality can be read off from the proof of \cite[Corollary 13]{BDDDEGOP}.

\begin{proposition}\label{prop:small}
Suppose that every edge has at most two vertices. Let $c_1\ge c_2\ge\dots\ge c_n$ be the numbers $c(x)$ of all vertices $x$ in decreasing
order, and let $c_{n+1}=0$. Then
\[
\Ls(H,w)=c_1-c_2+c_3-\dots+(-1)^{n-1}c_n .
\]
So $\Ls(H,w)=\max_{x\in V}c(x)$ if and only if $c_i=c_{i+1}$ for all even $i\le n$.
\end{proposition}

\begin{proof}
Let $t(x)=1$ for $x\in L$ and $t(x)=-1$ for $x\in R$. An edge $\{x\}$ contributes $w(\{x\})\,t(x)$ to the score, and an edge
$e=\{x,y\}$ contributes $w(e)(t(x)+t(y))/2$. So the score is the sum of all $c(x)t(x)$, that is, the sum of $c$ over $L$ minus the
sum of $c$ over $R$. Suppose that Left always claims a free vertex with the largest $c$. Before her $i$-th move only $2i-2$ vertices are
claimed, so her $i$-th vertex $x$ has $c(x)\ge c_{2i-1}$. Hence the sum over $L$ is at least $c_1+c_3+\cdots$, the sum over $R$ is at most
$c_2+c_4+\cdots$, and the score is at least the right-hand side. If Right always claims a free vertex with the largest $c$, his $i$-th
vertex $x$ has $c(x)\ge c_{2i}$, and the score is at most the right-hand side. The last statement follows, because the
right-hand side is $c_1-(c_2-c_3)-(c_4-c_5)-\cdots$, and no bracket is negative.
\end{proof}

In the star of \cite{BDDDEGOP} the center has $c(x)=(\Delta+1)/2$, and the other $\Delta-1$ vertices have $c(y)=1/2$. So the bound
is attained when $\Delta$ is odd. The star is far from the only example. Take a graph with an odd number of vertices in which all degrees are equal, and add the
edge $\{x\}$ for every vertex $x$. Then $c(x)=(\Delta+1)/2$ for all vertices, and the score is $(\Delta+1)/2$.

\subsection{Large edges}

From now on the edges have no weights. By \eqref{eq:identity}, Left cannot reach $c(x)$ when an edge that contains $x$ is split, unless
$\sigma'>0$. An edge with many vertices is easy to split. For example, if all edges have $k$ vertices and contain $x$, then the score is
at most $\Delta(H)/2^{k-1}$: if Left begins with $x$, Right can use the strategy of Erd\H{o}s and Selfridge \cite{ES} in the form of
\cite[Theorem 10]{BDDDEGOP}, and otherwise he claims $x$. For other hypergraphs the size of the edges need not help Right.

\begin{theorem}\label{thm:uniform}
Let $k\ge2$ and $d\ge\binom{2k-1}{k-1}$ be integers. There is a hypergraph $H$ without repeated edges in which all edges have $k$
vertices, such that $\Delta(H)=d$ and $\Ls(H)=\lfloor d/2\rfloor$. It has a vertex $x$ such that $H$ together with the edge
$\{x\}$ has maximum degree $d+1$ and score $\lfloor(d+2)/2\rfloor$.
\end{theorem}

So, up to rounding, both bounds of Corollary~\ref{cor:conj} are attained for every $k\ge2$ and every large $\Delta$. For $k=2$ a
star with $d$ edges has these properties by Proposition~\ref{prop:small}. From now on let $k\ge3$ and $s=k-1$.

We define a hypergraph $G_k$ with the $2k+1$ vertices $x$, $p$, $q$, $a_1,\dots,a_s$, $b_1,\dots,b_s$. Let $A=\{a_1,\dots,a_s\}$,
$B=\{b_1,\dots,b_s\}$ and $Z=A\cup B$. The sets $\{a_i,b_i\}$ are called \emph{pairs}, and a \emph{transversal} is a subset of $Z$ that contains
exactly one vertex of each pair. For example, $A$ and $B$ are transversals. The edges of $G_k$ are
\begin{enumerate}
\item[(1)] $\{x\}\cup A$ and $\{x\}\cup B$,
\item[(2)] $\{p,q\}\cup Y$ for all $Y\subset Z$ with $s-1$ vertices,
\item[(3)] $\{p\}\cup Y$ for all transversals $Y$ other than $A$ and $B$,
\item[(4)] $\{q\}\cup Y$ for all $Y\subset Z$ with $s$ vertices that are not transversals.
\end{enumerate}
They all have $k$ vertices. Figure~\ref{fig:fano} shows $G_3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05]
  \draw (0,0)--(4,0)--(2,3.464)--(0,0);
  \draw (0,0)--(3,1.732);
  \draw (4,0)--(1,1.732);
  \draw (2,3.464)--(2,0);
  \fill (0,0) circle (2.2pt);
  \fill (4,0) circle (2.2pt);
  \fill (2,3.464) circle (2.2pt);
  \fill (2,0) circle (2.2pt);
  \fill (1,1.732) circle (2.2pt);
  \fill (3,1.732) circle (2.2pt);
  \fill (2,1.155) circle (2.2pt);
  \node[left] at (-0.05,0) {$a_1$};
  \node[right] at (4.05,0) {$a_2$};
  \node[above] at (2,3.52) {$b_2$};
  \node[below] at (2,-0.05) {$x$};
  \node[left] at (0.92,1.8) {$p$};
  \node[right] at (3.08,1.8) {$q$};
  \node at (2.27,1.6) {$b_1$};
\end{tikzpicture}
\caption{The hypergraph $G_3$. Its ten edges are the six lines of the picture and the four sets $\{p,q,z\}$ with
$z\in\{a_1,a_2,b_1,b_2\}$. With the line $\{x,p,q\}$ in place of these four sets it would be the Fano plane.}
\label{fig:fano}
\end{figure}

\begin{lemma}\label{lem:gadget}
Suppose that on $G_k$ Left has claimed $x$, all other vertices are free, and Right is to move. Then Left can reach a score of at least $1$.
\end{lemma}

\begin{proof}
Each player still gets $k$ vertices. Let $Y$ be the set of vertices of $Z$ that Left has at the end. We claim that the score is at least $1$ in each of
the following three cases.
\begin{enumerate}
\item[(a)] Left has $p$ and $q$.
\item[(b)] Left has $p$, Right has $q$, and $Y$ is a transversal.
\item[(c)] Left has $q$, Right has $p$, and $Y$ is $A$ or $B$ or not a transversal.
\end{enumerate}
In case (a) $Y$ has $s-1$ vertices, and Left has the edge $\{p,q\}\cup Y$. Right has no edge, because every edge contains $x$, $p$ or $q$.

In the other two cases $Y$ and $Y'=Z\setminus Y$ have $s$ vertices each. Right has an edge only if the set of all his vertices is an edge, and
this set is $\{q\}\cup Y'$ in case (b) and $\{p\}\cup Y'$ in case (c). If $Y$ is $A$ or $B$, then $Y'$ is $B$ or $A$. So Left has the edge
$\{x\}\cup Y$, and neither $\{p\}\cup Y'$ nor $\{q\}\cup Y'$ is an edge. If $Y$ is another transversal, then so is $Y'$. This is case (b), Left has
the edge $\{p\}\cup Y$, and $\{q\}\cup Y'$ is not an edge. If $Y$ is not a transversal, then neither is $Y'$. This is case (c), Left has the
edge $\{q\}\cup Y$, and $\{p\}\cup Y'$ is not an edge.

It remains to show that Left can reach one of the three cases.

\emph{Right begins with $q$.} Left claims $p$. From then on she answers each vertex of $Z$ with the other vertex of its pair. This leads to
case (b).

\emph{Right begins with a vertex $z$ of $Z$.} Left claims $p$. If Right does not claim $q$ with his next move, she claims $q$, and we are in case
(a). If he does, she claims the other vertex of the pair of $z$ and goes on as before. This leads to case (b).

\emph{Right begins with $p$.} Left claims $q$. Now Right has to claim a vertex of $Z$. The definition of $G_k$ does not change when the pairs are
permuted, or when every $a_i$ is exchanged with $b_i$. So we may assume that he claims $a_1$. Left claims $b_2$. From then on, whenever Right is to move
and Left has not yet reached her goal, there are an index $j\ne1$ and a set $I$ of indices other than $1$ and $j$ such that
\begin{center}
Right has $a_1$ and all $a_i$ with $i\in I$,\\
Left has $b_j$ and all $b_i$ with $i\in I$,
\end{center}
and the free vertices are $b_1$, $a_j$ and both vertices of all other pairs. This is true at first, with $j=2$ and $I=\emptyset$. Right has three
kinds of moves.
If he claims $b_1$, he has a whole pair. Then $Y$ is not a transversal, whatever happens later, and this is case (c).
If he claims a vertex of a pair whose two vertices were free, Left claims $a_j$ and has a whole pair. Again this is case (c).
If he claims $a_j$, Left claims $b_l$ in a pair whose two vertices are free, and the position is as described, with $l$ in place of $j$ and with $j$ in
$I$. If there is no such pair, then $b_1$ is the last free vertex. Left claims it and has $Y=B$, which is case (c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform} for $k\ge3$]
In $G_k$ the vertex $x$ has degree $2$. For every set $Y\subset Z$ with $s$ vertices other than $A$ and $B$, exactly one of $\{p\}\cup Y$ and
$\{q\}\cup Y$ is an edge. So a vertex of $Z$ has degree
\[
1+\binom{2s-1}{s-2}+\binom{2s-1}{s-1}-1=\binom{2s}{s-1}.
\]
The degree of $p$ is $\binom{2s}{s-1}+2^s-2$, and the degree of $q$ is $\binom{2s}{s-1}+\binom{2s}{s}-2^s$. Since $2^s\le\binom{2s}{s}$ and
$\binom{2s}{s-1}+\binom{2s}{s}=\binom{2k-1}{k-1}$, all vertices other than $x$ have degree less than $\binom{2k-1}{k-1}$.

Let $m=\lfloor d/2\rfloor$. Take $m$ copies of $G_k$ that have the vertex $x$ in common and nothing else. If $d$ is odd, add one more edge,
which consists of $x$, $p$, $q$ and $k-3$ vertices of $Z$ in one of the copies. Let $H$ be the resulting hypergraph. No edge is repeated, $x$ has degree
$d$, and all other vertices have degree at most $\binom{2k-1}{k-1}\le d$. So $\Delta(H)=d$.

Left begins with $x$. The other vertices form $m$ sets of $2k$ vertices, one for each copy. Whenever Right claims a vertex in one of these sets, Left
answers in the same set with the strategy of Lemma~\ref{lem:gadget}. She can do so, because $2k$ is even. So she gets a score of at least $1$ from each copy.
The additional edge, if there is one, contains $x$ and cannot belong to Right. Hence $\Ls(H)\ge m$. By Corollary~\ref{cor:conj} $\Ls(H)\le d/2$, and the score is
an integer. So $\Ls(H)=m$. If the edge $\{x\}$ is added, the same strategy gives at least $m+1$, and Corollary~\ref{cor:conj} gives at most $(d+2)/2$.
\end{proof}

For $k=3$ three copies are already enough, because $p$ and $q$ have degree $6$ in $G_3$ and the vertices of $Z$ have degree $4$. So the theorem
holds for $k=3$ and all $d\ge6$. The hypergraph for $d=6$ has $19$ vertices, $30$ edges with three vertices each, and score $3$.

\section{Computations}

No proof in this paper needs a computer. The hypergraph $G_3$ was found by a computer search. Two programs in Python, which are ancillary files of
this paper, check the finite statements. They need no other packages, and each runs for a few seconds.

The function \file{solve} of the program \file{verify.py} knows only the rules of the game and looks at every position. With this
function the program checks Theorem~\ref{thm:bound}, for every first move, on all $32{,}906$ hypergraphs without repeated edges on
the vertex sets $\{1,\dots,n\}$ with $n\le4$ and on $1{,}500$ random hypergraphs with weights and up to seven vertices. It checks equation \eqref{eq:identity} on $400$ random hypergraphs with weights, for all ways to divide the vertices, and
the more general statement after the proof on $300$ random games. It checks Proposition~\ref{prop:small} and the examples after it on small
hypergraphs, and the bound $\Delta(H)/2^{k-1}$ of Section~\ref{sec:equality} for $k=3$ and at most six vertices. For $k=3,\dots,6$ it goes
through all end positions in the proof of Lemma~\ref{lem:gadget}, and it finds that the best score in this lemma is exactly $1$. For $k=3$, $4$ and
$5$ it plays the strategy of the proof against every play of Right. For $k=3$ and $d=6$, $7$ it confirms both scores in
Theorem~\ref{thm:uniform}. These hypergraphs are too large for \file{solve}. So the program computes the lower bound copy by copy, as
in the proof, and takes the upper bound from Theorem~\ref{thm:bound}.

The program \file{second\_check.py} has no code in common with the first one and uses other methods. It repeats the check of Theorem~\ref{thm:bound} for $n\le4$ and
that of the score in Lemma~\ref{lem:gadget} for $k=3,\dots,6$. For $k=3$ and $d=6$ it also solves the game on the hypergraph of
Theorem~\ref{thm:uniform} completely, for all first moves, and finds the score $3$. The edges of the examples are in the file \file{examples.json}.

\section{A question}\label{sec:question}

The number $\binom{2k-1}{k-1}$ in Theorem~\ref{thm:uniform} comes from the construction. We do not know how small $d$ can be.

\begin{question}
Let $k\ge3$. For which $d\ge2$ is there a hypergraph $H$ without repeated edges in which all edges have $k$ vertices, such that
$\Delta(H)=d$ and $\Ls(H)=\lfloor d/2\rfloor$?
\end{question}

For $d\le k/2$ there is none, because in this case $\Ls(H)=0$. This follows from a pairing strategy as in the work of Hales and Jewett
\cite{HJ}: any $m$ edges together have at least $km/d\ge2m$ vertices. By Hall's theorem we can therefore assign two vertices of $e$ to every
edge $e$ so that no vertex is assigned twice. Whenever Left claims one of the two vertices of an edge, Right claims the other one if it is
free. So Left gets no edge, the score is at most $0$, and by Lemma~\ref{lem:first} it is $0$.

For $k=3$ the Fano plane shows that $d=3$ is possible. Left gets four of its seven points and Right gets three. A set of four points either
contains exactly one line, or it contains none and the other three points are a line. So the score is $1$ or $-1$, and by
Lemma~\ref{lem:first} Left can reach $1$. Since the copies of $G_3$ give all $d\ge6$, only $d=2$, $4$ and $5$ are left for $k=3$.

\subsection*{Acknowledgments}
The examples, the proofs, the programs and the text were made with generative AI tools under the author's
direction. The author takes full responsibility for the contents.

\end{document}